\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{needspace}
\usepackage{booktabs,array}
\definecolor{ink}{HTML}{184D63}
\definecolor{markc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Classical prediction of single quantum echoes in weakly perturbed Clifford circuits},pdfauthor={Yan Ru Pei},pdfkeywords={out-of-time-order correlators, quantum echoes, random quantum circuits, Clifford circuits, classical simulation, operator spreading}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}

\newcommand{\cG}{\mathcal G}
\newcommand{\cI}{\mathcal I}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\hC}{\widehat C}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\tikzset{every picture/.append style={line width=0.6pt}}
\title{\bfseries Classical prediction of single quantum echoes\\ in weakly perturbed Clifford circuits}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 22, 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25556314}{doi:10.5281/zenodo.25556314}}
\begin{document}
\maketitle
\begin{abstract}
A quantum echo runs a circuit forwards, applies a local operator, and runs the circuit backwards. In the eight-point echoes of recent experiments the same circuit is used several times in both directions, and the value depends on the individual circuit. We prove that a classical computer can predict such values, circuit by circuit, for a family of random circuits in two dimensions. The circuits consist of layers of random two-qubit Clifford gates on a square lattice of \(n\) qubits. After each layer comes a layer of arbitrary weak one- and two-qubit gates, which need not commute or be equal. Each weak gate may differ from the identity by a constant times \(\sqrt{\log n/N}\), where \(N\) is the number of qubits times the number of layers. For every \(p\) there is a randomized polynomial-time algorithm that takes the description of one circuit and returns its echo with root mean square error at most \(n^{-p}\), averaged over the random Clifford gates and the coin tosses of the algorithm. The depth can be any power of \(n\), and the number of forward and backward runs can be any fixed number. The accuracy is enough to see how the echo differs from one circuit to another: for identical rotations by an angle \(\eta/\sqrt N\) with small \(\eta\), and depth at least of order \(\sqrt n\), the variance over circuits is at least \(\eta^4/(20N)\). The proof sorts the paths of Pauli operators into groups that are uncorrelated with each other. The random Clifford gates spread every Pauli operator over many qubits, and this makes all but polynomially many groups negligible. The theorem does not apply to circuits with strong non-Clifford gates throughout, such as those of the experiments.
\end{abstract}

\section{Introduction}

\subsection{Echoes of a single circuit}

Let \(U\) be a quantum circuit on \(n\) qubits. Run it, apply a Pauli operator \(B\) to one qubit, and run it backwards. The outcome is the operator \(A=U^\dagger BU\), and an echo experiment asks how far \(A\) fails to commute with a second Pauli operator \(M\) on another qubit. For a state \(\rho\) the \emph{four-point} and \emph{eight-point} echoes are
\begin{equation}\label{eq:F}
 F_k(U)=\Tr\bigl[\rho\,(AM)^{2k}\bigr],\qquad k=1,2 .
\end{equation}
They are also called out-of-time-order correlators of first and second order. In \(F_2\) the circuit \(U\) appears four times and its inverse four times, so the contributions of different Pauli operators in \(A\) can interfere.

To isolate this interference one subtracts an average in which random Pauli operators are inserted in the middle of the circuit \cite{Google}. We use the following version with one cut. Write \(U=U_sU_p\), put \(A_P=U_p^\dagger PU_s^\dagger BU_sPU_p\) for a Pauli string \(P\), and let
\begin{equation}\label{eq:X}
 X(U)=F_2(U)-\E_{P,Q}\Tr\bigl[\rho\,A_PMA_QMA_QMA_PM\bigr],
\end{equation}
where \(P\) and \(Q\) are independent uniform Pauli strings on all \(n\) qubits.

For a random circuit the average of such a quantity over circuits is often easier to compute than its value for one circuit. Experiments report the value for one given circuit, and the question is whether a classical computer can predict that value from the list of gates.

\subsection{The result}

Let \(L\ge4\) be even and place \(n=L^2\) qubits on the periodic \(L\times L\) square lattice. Its edges split into four perfect matchings, two horizontal and two vertical. The circuit has \(t\) layers,
\begin{equation}\label{eq:U}
 U=V_tC_t\cdots V_2C_2V_1C_1 .
\end{equation}
The Clifford layers \(C_1,\dots,C_t\) use the four matchings in turn, with an independent uniformly random two-qubit Clifford gate on each edge of the matching. Each \(V_j\) is a product of one- and two-qubit unitaries on disjoint sets of qubits. These unitaries are chosen before the Clifford gates are drawn and are otherwise arbitrary. We call them the \emph{perturbations} and let \(N=nt\). Their matrix entries are supplied to the algorithm with polynomially many digits.

The algorithm applies to more general words than \eqref{eq:F}. An \emph{echo word of order at most \(\kappa\)} is a number
\begin{equation}\label{eq:word}
 W=\Tr\Bigl[\rho\,Q_0\prod_{l=1}^{m}\bigl(U_l^\dagger B_lU_l\,Q_l\bigr)\Bigr],\qquad m\le\kappa ,
\end{equation}
where \(\rho\) is a stabilizer state, pure or mixed, the \(Q_l\) and \(B_l\) are Pauli strings, and \(U_l\) is the circuit \(U\) with fixed Pauli strings inserted between its layers. Stabilizer states include \(|0^n\rangle\langle0^n|\) and the infinite-temperature state \(2^{-n}I\). The strings and the state may not depend on the random Clifford gates. We also allow averages of echo words over the choice of the strings, when this choice can be sampled in polynomial time. Then \(F_1\) has order 2, and \(F_2\) and \(X\) are built from words of order 4.

\Needspace{12\baselineskip}
\begin{theorem}\label{th:main}
Fix \(\kappa\ge1\), \(a>0\), \(p>0\) and \(0<\gamma<1\). Let \(n^\gamma\le t\le n^{1/\gamma}\), and let every perturbation be within \(a\sqrt{\log n/N}\) of a multiple of the identity in operator norm. There is a classical randomized algorithm that takes the gates of one circuit and an echo word of order at most \(\kappa\), runs in time polynomial in \(n\), and returns a number \(\widehat W\) with
\[
 \E\,|\widehat W-W|^2\le n^{-2p}\qquad\text{for all }n\ge n_0(\kappa,a,p,\gamma).
\]
The expectation is over the Clifford gates and the coin tosses of the algorithm. The bound is uniform in the perturbations, the state and the word.
\end{theorem}

By Chebyshev's inequality, \(|\widehat W-W|\le n^{-p/2}\) with probability at least \(1-n^{-p}\) over the circuit and the coin tosses. In words, for almost every circuit of the family the algorithm predicts the echo of \emph{that} circuit, not of a typical one, to any accuracy that is a fixed power of \(1/n\).

The simplest example takes one fixed angle \(\theta\) and \(V_j=\prod_x e^{i\theta Z_x}\) for every \(j\). Then every two-qubit gate of the circuit is an independent draw from the same distribution, that of \((e^{i\theta Z}\otimes e^{i\theta Z})C\) with \(C\) a uniform Clifford gate. The theorem covers \(|\theta|\le a\sqrt{\log n/N}\).

A prediction of this kind is only interesting if the predicted value varies between circuits by more than the error. In the example it does.

\begin{proposition}\label{pr:var}
Let \(V_j=\prod_xe^{i\theta Z_x}\) with \(\theta=\eta/\sqrt N\), \(0<\eta\le10^{-3}\), and let \(10^4L\le t\). Let \(\rho=2^{-n}I\) or \(\rho=|0^n\rangle\langle0^n|\). Let \(B\ne I\) be a Pauli string and \(M\ne I\) a Pauli string that commutes with \(\rho\). Cut the circuit after layer \(\lfloor t/2\rfloor\) in the definition of \(X\). Then
\[
 \Var F_2\ge\frac{\eta^4}{20N}\qquad\text{and}\qquad\Var X\ge\frac{\eta^4}{20N}
\]
for the variance over the Clifford gates, while \(F_2=1\) and \(X=0\) for every circuit when \(\theta=0\).
\end{proposition}

So no number that is fixed in advance, such as the average over circuits, has a mean square error below \(\eta^4/(20N)\), while the algorithm of Theorem~\ref{th:main} reaches \(n^{-2p}\) for any prescribed \(p\) as long as the depth is at most a power of \(n\). The fluctuations are small. In this regime the average of \(F_2\) itself stays within \(132\,\eta^2\) of 1, as we note in Section~\ref{sec:var}.

\subsection{What the theorem does not cover}\label{sec:limits}

\begin{itemize}
\item \emph{Strong gates.} The squared distances of all perturbations from the identity add up to at most \(a^2\log n\). The allowed strength of one perturbation tends to zero as the system grows. Nothing is claimed for gates of fixed non-Clifford strength at a positive fraction of the positions, and in particular nothing for Haar-random gates. Section~\ref{sec:crit} allows in addition a number of order \(\log n\) of arbitrary gates.
\item \emph{Very weak gates.} The algorithm is a perturbation expansion around the Clifford circuit, of bounded order in the number of positions where the Pauli labels do not cancel. If the squared distances add up to at most \(n^{-\delta}\) for a fixed \(\delta>0\), a plain expansion with a bounded total number of nontrivial Pauli operators already has the accuracy of Theorem~\ref{th:main}, by the orthogonality used in Section~\ref{sec:proof}. For expectation values such expansions are analysed in \cite{Lerch,Meyer}. The theorem says more only when this sum is larger than every fixed negative power of \(n\), up to order \(\log n\).
\item \emph{Worst cases.} The error is a mean over the random Clifford gates. For exceptional circuits the algorithm can be wrong.
\item \emph{Noise.} The circuits are ideal.
\item \emph{Practical cost.} The exponent of the running time grows with \(p\), \(a\), \(\kappa\) and \(1/\gamma\), and we made no attempt to make it small. We do not propose the algorithm as a practical method.
\end{itemize}

\subsection{Experiments and other recent work}\label{sec:earlier}

Google Quantum AI measured second-order correlators of random circuits on up to 65 qubits of a superconducting processor, with random single-qubit gates and iSWAP-like two-qubit gates, and isolated the interference by a subtraction like \eqref{eq:X} \cite{Google}. A 56-qubit experiment measured an echo between two versions of a kicked Ising circuit that differ by a few rotations \cite{IBM}, and a 64-qubit trapped-ion experiment used circuits that conserve a charge \cite{Ghar}. All three use many non-Clifford gates of fixed strength, so Theorem~\ref{th:main} says nothing about them.

Several classical algorithms for echoes were posted in November and December 2026. Table~\ref{ta:work} compares what they establish.

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
Work & Circuits & Quantity & What is shown\\
\midrule
Lewis et al.\ \cite{Lewis} & 1D brickwork, Haar-random gates, any depth & \(F_1\) of single circuits, infinite temperature & Polynomial time, mean square error over circuits, proved\\
Liu et al.\ \cite{Liu} & 1D brickwork, Haar-random gates & \(F_1\), \(F_2\) of single circuits, infinite temperature & Error bound for the bulk of the circuit under two assumptions that are supported by arguments and numerics\\
Suchsland et al.\ \cite{Such} & Random circuits, any geometry & \(F_1\) and charge correlators of single circuits & Polynomial time at fixed interference volume, accuracy studied numerically\\
Anand et al.\ \cite{Anand} & Locally scrambled circuits, any geometry & Averages over circuits & Sampling algorithm for the average of \(F_1\), approximations at higher order\\
Bermejo, Cerezo \cite{BC}, C\'ardenes Wuttig et al.\ \cite{Wuttig} & Circuits of the experiments & \(F_1\), \(F_2\) of single circuits & Numerical agreement, no error bound\\
Theorem~\ref{th:main} & 2D, random Clifford gates with weak perturbations & Echo words of any fixed order, single circuits, stabilizer states & Polynomial time, mean square error over circuits, proved\\
\bottomrule
\end{tabular}
\caption{Classical algorithms for echoes, as stated in the versions cited in the references.}\label{ta:work}
\end{table}

The closest result is the theorem of Lewis, Mele, de Wolf, McClean and Abbas \cite{Lewis}. It has the same form as ours, a mean square error over circuits for the value of the given circuit, and neither result contains the other. Their gates are Haar random, hence far stronger than ours, but the circuit is one-dimensional and the correlator is of first order. They announce an extension to the state \(|0^n\rangle\langle0^n|\), and they point out that their results do not apply to second-order correlators in two dimensions. We reach two dimensions and every fixed order by restricting to weak perturbations. The two-dimensional problem for Haar-random gates remains open, also after this paper. For arbitrary circuits, computing such correlators is a hard problem in the worst case, see the discussion in \cite{Liu}.

Fluctuations between circuits were studied by Mele, Mele, McClean and O'Brien \cite{Mele}. For broad families of local random circuits they prove that correlators of every fixed order have a variance of at least an inverse power of \(n\) in some range of depths. Their theorem uses that the average drops by a constant amount as the depth grows, and they remark that a smaller drop gives a smaller bound at some depth in the range. In Proposition~\ref{pr:var} the average stays close to 1, and we use a different, more direct argument, which holds at every depth from \(10^4L\) on. They also prove an error bound for a classical algorithm that computes \(F_1\) of single one-dimensional circuits at the critical depth in time \(2^{O(\sqrt{n\log n})}\).

Classical methods built on Clifford circuits and small angles have mostly been analysed for ordinary expectation values. Clifford perturbation theory \cite{Beg} expands in the non-Clifford rotations. Lerch et al.\ \cite{Lerch} and Meyer et al.\ \cite{Meyer} bound the error of small-angle expansions, and the orthogonality of terms that are odd in different independent random angles, which we use below, is a main tool in \cite{Lerch}. Angrisani et al.\ \cite{Ang} treat expectation values in locally scrambled circuits without a restriction to small angles, in quasi-polynomial time when the error is an inverse power of \(n\). Pashayan et al.\ \cite{Pash} and Bravyi and Gosset \cite{BG} simulate circuits with few non-Clifford gates, at a cost that is exponential in their number or strength. Dowling \cite{Dow} and Wang and Li \cite{WL} show that correlators can be computed from a compressed form of the evolved operator, a matrix-product operator or its largest Pauli terms, when suitable entropies of the operator grow only logarithmically. Ding, King and Schuster \cite{DKS} compute correlators of single sparse random Hamiltonians without spatial structure. In an earlier paper \cite{Pei} we gave exact formulas for the eight-point echo in one engineered family of circuits on the square lattice. The present result concerns a random family and does not use those formulas.

\subsection{How the proof works}\label{sec:idea}

Expand every perturbation in Pauli operators, in each of its occurrences in the word. The word becomes a sum over exponentially many paths. In every path all operators are Pauli strings that are moved around by Clifford gates.

\emph{Grouping.} The same perturbation occurs up to \(2\kappa\) times, because the circuit runs forwards and backwards several times. The paths in which it is chosen in the same way can interfere, so they have to be added before they are squared. Conjugating the layers of the circuit with random Pauli strings does not change the law of the Clifford gates. It multiplies each path by a random sign, which depends only on the sum \(s_i\) of the Pauli labels chosen at each position \(i\). Paths with the same \(s=(s_i)\) form a \emph{sector}. Different sectors are orthogonal, so the mean square error of leaving out sectors is the sum of their squares. A position with \(s_i\ne0\) is called a \emph{mark}. A mark costs a factor of order \(b_i\), the size of the perturbation, and a position without a mark only costs a factor \(1+O(b_i^2)\).

\emph{A first bound.} Since \(\sum b_i^2=O(\log n)\), the squared mass of the sectors with \(h\) marks is at most \(n^{O(1)}(C\log n)^h/h!\). Sectors with more than a large multiple of \(\log n\) marks can be dropped. This alone leaves \(n^{O(\log n)}\) sectors, and hence a quasi-polynomial algorithm.

\emph{Spreading.} To get down to a bounded number of marks we use the randomness of the Clifford gates once more. A sector contributes only if the Pauli string that remains at the end belongs to the stabilizer group of the state. A single mark that is separated from all others in time inserts a Pauli operator that is not cancelled nearby. Over the next polylogarithmic number of layers the Clifford gates spread it to a nearly uniform string on many qubits, and the probability that this string ends in a prescribed coset of commuting strings is smaller than every power of \(1/n\). Hence every mark must have another mark nearby in time, unless it is close to one of the two ends of the circuit (Figure~\ref{fi:marks}). In such a cluster only one mark can be placed freely. Each of the others gains a negative power of \(n\), because the perturbations in a short time window have little total weight. So the sectors with \(h\) marks together have squared mass at most \(n^{O(1)-ch/3}\) for some \(c>0\), and a bounded number of marks is enough. The remaining sectors are polynomially many, and each is estimated by sampling.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.098\textwidth,y=1cm]
\draw[->] (0,0)--(9.75,0) node[below left,yshift=-1pt] {\small layer};
\foreach \x in {0.6,9.1} \draw (\x,-0.12)--(\x,0.12);
\node[below] at (0.6,-0.12) {\small \(1\)};
\node[below] at (9.1,-0.12) {\small \(t\)};
\foreach \x/\y in {2.0/0,2.28/0,2.5/0,7.6/0,7.86/0} \fill[ink] (\x,\y) circle (2.3pt);
\draw[ink] (1.8,-0.26) rectangle (2.7,0.26);
\draw[ink] (7.4,-0.26) rectangle (8.06,0.26);
\node[ink,above] at (2.25,0.28) {\small cluster};
\node[ink,above] at (7.73,0.28) {\small cluster};
\fill[markc] (5,0) circle (2.7pt);
\draw[markc,<->] (4.15,0.34)--(4.95,0.34);
\draw[markc,<->] (5.05,0.34)--(5.85,0.34);
\node[markc,above] at (4.55,0.34) {\small \(w\)};
\node[markc,above] at (5.45,0.34) {\small \(w\)};
\node[markc,below] at (5,-0.14) {\small isolated mark};
\end{tikzpicture}
\caption{Marks are the positions where the Pauli labels chosen in the different runs of the circuit do not add up to zero. A sector with an isolated mark survives with a probability smaller than every power of \(1/n\), because the \(w\) layers of random Clifford gates on one side or the other of the mark spread a nonzero Pauli string. Sectors in which every mark has a neighbour in time are few and carry little weight.}\label{fi:marks}
\end{figure}

Section~\ref{sec:crit} states this as a theorem about general circuits, with the spreading of Pauli strings as a hypothesis, and Section~\ref{sec:proof} proves it. Section~\ref{sec:spread} verifies the hypothesis for random two-qubit gates and completes the proof of Theorem~\ref{th:main}. Section~\ref{sec:var} proves Proposition~\ref{pr:var}.

\section{A general criterion}\label{sec:crit}

\subsection{Notation}

A \emph{Pauli string} is a tensor product of the matrices \(I,X,Y,Z\). Its \emph{label} is the corresponding element of \(\F_2^{2n}\), so that the label of a product is the sum of the labels and phases are ignored. Two strings with labels \(x,y\) commute or anticommute, and we write \(\chi(x,y)=1\) or \(-1\) accordingly. For fixed \(x\) the map \(y\mapsto\chi(x,y)\) is a character of the group \(\F_2^{2n}\), and different \(x\) give different characters. A subspace \(\cI\subset\F_2^{2n}\) is \emph{isotropic} if \(\chi=1\) on \(\cI\times\cI\). A Clifford unitary \(C\) maps Pauli strings to Pauli strings up to sign, and we write \(\hC\) for the linear map on labels induced by \(P\mapsto C^\dagger PC\). It is invertible and preserves \(\chi\). We write \(\log\) for the natural logarithm.

A stabilizer state is \(\rho=2^{-n}\sum_{g\in\cG}g\), where \(\cG\) is a commuting group of Pauli strings with signs that does not contain \(-I\). The labels of \(\cG\) form an isotropic subspace \(\cI_\rho\). For a Pauli string \(P\) the number \(\Tr\rho P\) has modulus at most 1, and it vanishes unless the label of \(P\) is in \(\cI_\rho\).

\subsection{Hypotheses and statement}

We consider circuits \eqref{eq:U} with at most a polynomial number \(t\) of layers, in which \(C_1,\dots,C_t\) are random Clifford unitaries on \(n\) qubits with any joint law, given by polynomial-size Clifford circuits. Each layer \(V_j=\bigotimes_iV_i\) is a product of unitaries on disjoint blocks of at most \(q\) qubits which together cover all qubits. A block may carry the identity. We index the blocks of all layers by \(i\) and call them \emph{positions}. The \(V_i\) do not depend on the Clifford unitaries, and their matrix entries can be computed to polynomially many digits in polynomial time. Let
\[
 V_i=\sum_Pv_i(P)\,P
\]
be the expansion in Pauli strings on the block. Since \(V_i\) is unitary, \(|v_i(P)|\le1\). We make three assumptions, with fixed constants \(q\), \(\alpha\) and \(c>0\).
\begin{enumerate}
\item[(H1)] \emph{Pauli invariance.} For all fixed Pauli strings \(R_1,\dots,R_t\), and \(R_0=I\), the sequence \((R_jC_jR_{j-1})_{1\le j\le t}\) has the same law as \((C_j)_{1\le j\le t}\), up to global phases.
\item[(H2)] \emph{Spreading.} There are integers \(w=w(n)\ge1\) and numbers \(\varepsilon_n\) that tend to zero faster than every power of \(1/n\), such that the following holds for any \(w\) successive layers \(j+1,\dots,j+w\). For every label \(x\ne0\) and every translate \(z+\cI\) of an isotropic subspace, almost surely
\[
 \Prob\bigl(\hC_{j+1}\hC_{j+2}\cdots\hC_{j+w}\,x\in z+\cI\;\big|\;C_i,\ i\notin\{j+1,\dots,j+w\}\bigr)\le\varepsilon_n .
\]
\item[(H3)] \emph{Weights.} At most \(\alpha\log n\) positions are \emph{exceptional}, and the \(V_i\) there are arbitrary. At every other position, called \emph{ordinary}, there is a known number \(0\le b_i\le1\) with \(|v_i(P)|\le b_i\) for all \(P\ne I\). The sum \(T=\sum b_i^2\) over the ordinary positions is at most \(\alpha\log n\), and the part of the sum in any \(4w+1\) successive layers is at most \(n^{-c}\).
\end{enumerate}

\begin{theorem}\label{th:crit}
Assume \textup{(H1)} to \textup{(H3)}, and fix \(\kappa\ge1\) and \(p>0\). There is a randomized classical algorithm, polynomial in \(n\), that takes the circuit, the numbers \(b_i\), the list of exceptional positions and an echo word \(W\) of order at most \(\kappa\), and returns \(\widehat W\) with \(\E|\widehat W-W|^2\le n^{-2p}\) for all large \(n\). The expectation is over the \(C_j\) and the coin tosses.
\end{theorem}

The word \(W\) is as in \eqref{eq:word}, with data that do not depend on the \(C_j\), or an average of such words over a distribution of the strings \(Q_l,B_l\) and the insertions that can be sampled in polynomial time.

\begin{remark}\label{re:quasi}
Assumption (H2) and the bound on successive layers in (H3) are only used to reduce the number of marks from order \(\log n\) to a constant. Without them the proof gives an algorithm that runs in time \(n^{O(\log n)}\), see the end of Section~\ref{sec:count}.
\end{remark}

\section{Proof of the criterion}\label{sec:proof}

\subsection{Random Pauli frames}

Draw independent uniform Pauli strings \(R_1,\dots,R_t\), independent of the circuit, and set \(R_0=I\). Let
\[
 C_j'=R_jC_jR_{j-1},\qquad V_j'=R_jV_jR_j .
\]
By (H1) the sequence \(C'=(C_j')\) has the law of \((C_j)\) for every value of \(R=(R_j)\). So \(C'\) and \(R\) are independent. Since \(V_j'C_j'=R_j(V_jC_j)R_{j-1}\), the frames cancel between successive layers. An inserted Pauli string only picks up a sign when it is moved through a frame, and this sign appears twice in \(U_l^\dagger B_lU_l\). Hence, if \(U_l'\) is built from the primed layers with the same insertions,
\[
 U_l'^\dagger B_lU_l'=U_l^\dagger R_tB_lR_tU_l=\chi(B_l,R_t)\,U_l^\dagger B_lU_l .
\]
The word \(W'\) of the primed circuit is therefore \(\tau W\) with the known sign \(\tau=\prod_l\chi(B_l,R_t)\). It is enough to estimate \(W'\).

\subsection{Sectors}

Let \(R^{(i)}\) be the restriction of the frame to position \(i\). It is a uniform label on the block, and the \(R^{(i)}\) are independent because the blocks of one layer are disjoint and cover all qubits. We have
\[
 V_i'=\sum_Pv_i(P)\,\chi(P,R^{(i)})\,P,\qquad V_i'^\dagger=\sum_P\overline{v_i(P)}\,\chi(P,R^{(i)})\,P .
\]
Insert these sums at all \(2m\le2\kappa\) occurrences of \(V_i'\) or its adjoint in \(W'\). This gives a sum over \emph{paths}, that is, over the choice of a tuple of \(2m\) Pauli strings at each position. The signs of the frame multiply to \(\chi(s_i,R^{(i)})\), where \(s_i\) is the sum of the labels in the tuple. Collect the paths with the same \(s=(s_i)\) in one sector,
\begin{equation}\label{eq:sectors}
 W'=\sum_s\chi(s,R)\,w_s(C'),\qquad\chi(s,R)=\prod_i\chi(s_i,R^{(i)}) .
\end{equation}
Here \(w_s(C')\) is the sum over the paths of the sector of the product of the coefficients \(v_i\) and \(\overline{v_i}\) with the trace of the resulting product of Pauli strings against \(\rho\), with all signs from the Clifford unitaries. The functions \(\chi(s,\cdot)\) are different characters of the group of all frames, hence orthonormal. As \(C'\) and \(R\) are independent, for every set \(S\) of sectors
\begin{equation}\label{eq:parseval}
 \E\Bigl|\sum_{s\in S}\chi(s,R)w_s(C')\Bigr|^2=\sum_{s\in S}\E|w_s(C')|^2 .
\end{equation}

Let \(D=16^{q\kappa}\). This is at least the number of tuples at one position, and at least the number of labels of one block. At an ordinary position with \(s_i=0\) the tuple of identities has a coefficient of modulus at most 1. Every other tuple with sum zero contains at least two nontrivial strings and has a coefficient of modulus at most \(b_i^2\). If \(s_i\ne0\), at least one string is nontrivial. So the coefficients at position \(i\) have absolute sum at most
\begin{equation}\label{eq:g}
 g_i(s_i)=\begin{cases}1+Db_i^2,&i\text{ ordinary},\ s_i=0,\\ Db_i,&i\text{ ordinary},\ s_i\ne0,\\ D,&i\text{ exceptional},\end{cases}
\end{equation}
and since the traces have modulus at most 1,
\begin{equation}\label{eq:env}
 |w_s(C')|\le g(s):=\prod_ig_i(s_i) .
\end{equation}
An ordinary position with \(s_i\ne0\) is called a \emph{mark} of \(s\). For a set \(H\) of \(h\) ordinary positions, sum \(g(s)^2\) over all sectors whose set of marks is \(H\). The exceptional positions contribute at most \(D^3\) each, the unmarked ones \((1+Db_i^2)^2\le e^{2Db_i^2}\), and the marks \(D^3b_i^2\). With \(B_0=3\alpha\log D+2D\alpha\) this gives
\begin{equation}\label{eq:mass}
 \sum_{s:\,\text{marks}=H}g(s)^2\le n^{B_0}\prod_{i\in H}D^3b_i^2 .
\end{equation}

\subsection{Isolated marks}

All paths of a sector lead to the same final label. To see this, pull every Pauli string in the word back to the input. In each factor \(U_l'^\dagger B_lU_l'\) the inserted strings occur twice and cancel as labels. The label \(\beta=\sum_lB_l\) enters at the output, and the labels chosen at layer \(j\) enter with their sum over all occurrences, which is \(s^{(j)}=(s_i)_{i\in\text{layer }j}\). As the maps on labels are linear, the final label is
\begin{equation}\label{eq:recursion}
 \lambda=\hC_1'y_1+\textstyle\sum_lQ_l,\qquad y_t=s^{(t)}+\beta,\qquad y_{j}=s^{(j)}+\hC_{j+1}'\,y_{j+1}\quad(1\le j<t).
\end{equation}
Thus \(w_s(C')=0\) unless \(\lambda\in\cI_\rho\).

Call a mark in layer \(j\) \emph{isolated} if \(2w<j<t-2w\) and no other mark of \(s\) and no exceptional position lies in a layer \(j'\) with \(|j'-j|\le2w\).

\begin{lemma}\label{le:iso}
If \(s\) has an isolated mark, then \(\Prob(w_s(C')\ne0)\le2\varepsilon_n\).
\end{lemma}
\begin{proof}
Let the mark be in layer \(j\). Then \(s^{(j)}\ne0\), and \(s^{(j')}=0\) for \(0<|j'-j|\le2w\). The recursion \eqref{eq:recursion} runs from \(t\) down to 1. The label \(y_{j+w}\) depends only on the Clifford unitaries \(C'_{i}\) with \(i>j+w\). We distinguish two cases.

Suppose \(y_{j+w}\ne0\). Then \(y_j=s^{(j)}+z\) with \(z=\hC'_{j+1}\cdots\hC'_{j+w}\,y_{j+w}\). Given all Clifford unitaries outside the layers \(j+1,\dots,j+w\), the final label is an affine function \(\lambda=\Lambda z+\mathrm{const}\), where \(\Lambda=\hC_1'\cdots\hC_j'\) is invertible and preserves \(\chi\). So \(\lambda\in\cI_\rho\) means that \(z\) lies in a fixed translate of the isotropic subspace \(\Lambda^{-1}\cI_\rho\). By (H2) the conditional probability is at most \(\varepsilon_n\).

Suppose \(y_{j+w}=0\). Then \(z=0\) and \(y_j=s^{(j)}\ne0\). Now use the \(w\) layers \(j,j-1,\dots,j-w+1\) in the same way. No labels are added at layers \(j-1,\dots,j-w+1\). Given all Clifford unitaries outside these layers, which also determine whether \(y_{j+w}=0\), the event \(\lambda\in\cI_\rho\) requires \(\hC'_{j-w+1}\cdots\hC'_{j}\,s^{(j)}\) to lie in a fixed translate of an isotropic subspace. The conditional probability is again at most \(\varepsilon_n\).
\end{proof}

By \eqref{eq:env}, \eqref{eq:mass} and Lemma~\ref{le:iso}, the sectors with an isolated mark satisfy
\begin{equation}\label{eq:isomass}
 \sum_{s\text{ with an isolated mark}}\E|w_s(C')|^2\le2\varepsilon_nn^{B_0}\sum_{h\ge0}\frac{(D^3T)^h}{h!}\le2\varepsilon_nn^{B_0+D^3\alpha},
\end{equation}
which is smaller than every power of \(1/n\).

\subsection{Sectors in which no mark is isolated}\label{sec:count}

\begin{lemma}\label{le:count}
There is \(n_1\) such that for \(n\ge n_1\) and \(1\le h\le\log^2n\)
\[
 \sum_{H}\;\prod_{i\in H}D^3b_i^2\le n^{-ch/3},
\]
where \(H\) runs over the sets of \(h\) ordinary positions for which no mark is isolated when \(H\) is the set of marks.
\end{lemma}
\begin{proof}
We bound the sum by a sum over ordered \(h\)-tuples of positions. Join two of the \(h\) indices if their layers differ by at most \(2w\), and consider the connected components of this graph. In a component with \(r\ge2\) elements choose a spanning tree and a root. Each of the other \(r-1\ge r/2\) elements lies within \(2w\) layers of its parent. An index that is alone in its component is not isolated, so it lies within \(2w\) layers of an exceptional position, or among the first \(2w\) layers, or among the last \(2w+1\) layers. In total at least \(h/2\) of the indices are \emph{constrained} to a window of at most \(4w+1\) successive layers, which is determined by the parent or by one of at most \(\alpha\log n+2\) fixed anchors.

Each index is a root, or has one of \(h\) parents, or one of the anchors. So there are at most \((h+\alpha\log n+3)^h\) such descriptions. For a fixed description sum \(\prod b_i^2\) over the positions, parents before their children. A root contributes at most \(T\), and a constrained index at most \(n^{-c}\) by (H3), whatever its parent is. This gives at most \(\max(1,T)^hn^{-ch/2}\). Altogether the sum in the lemma is at most
\[
 \bigl[D^3\,(h+\alpha\log n+3)\,\max(1,\alpha\log n)\bigr]^h\,n^{-ch/2} .
\]
For \(h\le\log^2n\) the bracket is at most a power of \(\log n\), so it is at most \(n^{c/6}\) for large \(n\).
\end{proof}

Fix an integer \(K\) with \((K+1)c/3>B_0+2p+1\), and let \(S_K\) be the set of sectors with at most \(K\) marks and arbitrary labels at the exceptional positions. Let \(W_K'=\sum_{s\in S_K}\chi(s,R)w_s(C')\). By \eqref{eq:parseval}, the mean square of \(W'-W_K'\) is the sum of \(\E|w_s|^2\) over the sectors with more than \(K\) marks. Those with an isolated mark are covered by \eqref{eq:isomass}. Those with \(h>\log^2n\) marks have total mass at most \(n^{B_0}\sum_{h>\log^2n}(D^3\alpha\log n)^h/h!\) by \eqref{eq:mass}, which is smaller than every power of \(1/n\) because \(h!\ge(h/e)^h\). For the others Lemma~\ref{le:count} and \eqref{eq:mass} give at most \(n^{B_0}\sum_{h>K}n^{-ch/3}\le2n^{-2p-1}\) for large \(n\). Hence
\begin{equation}\label{eq:trunc}
 \E|W'-W'_K|^2\le3n^{-2p-1}\qquad\text{for large }n .
\end{equation}
There are at most \(D^{\alpha\log n}\sum_{h\le K}(ntD)^h\) sectors in \(S_K\), which is a polynomial in \(n\).

This also proves Remark~\ref{re:quasi}. If only (H1) and the bounds on \(T\) and on the number of exceptional positions are available, keep all sectors with at most \(C_0\log n\) marks. By \eqref{eq:mass} the rest has mass at most \(n^{B_0}\sum_{h>C_0\log n}(eD^3\alpha/C_0)^h\), which is below \(n^{-2p-1}\) for a large constant \(C_0\). The number of sectors kept is \(n^{O(\log n)}\), and the sampling below applies to them with \(n^{O(\log n)}\) copies and numbers of \(O(\log^2n)\) digits.

\subsection{Sampling the remaining sectors}\label{sec:sample}

Given the circuit, the algorithm draws \(R\) and computes \(C'\). For each \(s\in S_K\) it estimates \(\chi(s,R)w_s(C')\) as follows. At each position \(i\) independently, it draws a tuple of strings with sum \(s_i\), with probability proportional to a weight \(\omega_i\). At an ordinary unmarked position the weight is 1 for the tuple of identities and \(b_i^2\) for every other tuple. At a mark it is \(b_i\), and at an exceptional position it is 1. By the discussion before \eqref{eq:g}, \(\omega_i\) bounds the modulus of the coefficient of the tuple, and the sum of the weights at position \(i\) is at most \(g_i(s_i)\). The output for this sector is the product of \(\chi(s,R)\), the ratios of coefficient to probability at all positions, and the trace of the resulting product of Pauli strings against \(\rho\). If all weights at a mark vanish then \(w_s=0\) and the output is 0. The trace is computed exactly, with its phase, from the action of the Clifford unitaries on signed Pauli strings and a membership test in the group \(\cG\), in polynomial time \cite{AG}.

The output has conditional mean \(\chi(s,R)w_s(C')\) given \(C'\) and \(R\), and modulus at most \(g(s)\). For \(s\in S_K\)
\[
 g(s)\le D^{\alpha\log n}\,e^{DT}D^K\le n^{B_1}
\]
with a constant \(B_1\) for large \(n\). The sum \(Y\) of the outputs over all \(s\in S_K\) is thus an unbiased estimate of \(W_K'\) with \(|Y|\le n^{B_2}\). The average \(\overline Y\) of \(\lceil n^{2B_2+2p+1}\rceil\) independent copies has \(\E|\overline Y-W_K'|^2\le n^{-2p-1}\). Return \(\widehat W=\tau\overline Y\). Since \(\tau=\pm1\), we get from \eqref{eq:trunc}
\begin{equation}\label{eq:final}
 \E|\widehat W-W|^2=\E|\overline Y-W'|^2\le2\bigl(n^{-2p-1}+3n^{-2p-1}\bigr)\le n^{-2p}/2\qquad\text{for large }n .
\end{equation}

If the target is an average of echo words over random strings, draw the strings anew for each copy of \(Y\) and multiply the copy by the sign \(\tau\) for these strings. The estimate is then unbiased for the average of the truncated words. By Jensen's inequality the truncation error is no larger than the average of the errors for the single words. A difference of two such quantities, like \(X\), is estimated term by term with a slightly larger \(p\).

\subsection{Finite precision}

The algorithm can be run with rational numbers of polynomial length. First replace every \(b_i\) at an ordinary position by a dyadic number \(\tilde b_i\le1\) with \(b_i\le\tilde b_i\le b_i+n^{-H}\) and \(\tilde b_i\ge n^{-H}/2\). Since \(\tilde b_i^2\le b_i^2+3n^{-H}\) and there are at most \(nt\) positions, (H3) still holds for large \(n\) with \(\alpha+1\) and \(c/2\) in place of \(\alpha\) and \(c\), if \(H\) is a large constant. Next replace the coefficients \(v_i(P)\) by dyadic complex numbers of no larger modulus, with an error of at most \(n^{-H'}\). The coefficient of a tuple then changes by at most \(2\kappa n^{-H'}\), which is at most \(\zeta\omega_i\) with \(\zeta=8\kappa n^{2H-H'}\), because all weights \(\omega_i\) are now at least \(n^{-2H}/4\). For a path in the sector \(s\) the product of the coefficients changes by at most \(((1+\zeta)^{nt}-1)\prod_i\omega_i\). So \(W_K'\) changes by at most \(((1+\zeta)^{nt}-1)\,n^{B_2}\), which is below \(n^{-p-1}\) if \(H'\) is a large constant. The probabilities are ratios of integers with \(O(\log n)\) digits and can be sampled by rejection from fair coins. If we stop after \(n\) rejections and return 0 for that copy, this changes the mean square error by an exponentially small amount. All other operations are exact. These changes fit in the factor 2 left in \eqref{eq:final}, and Theorem~\ref{th:crit} is proved.\qed

\section{Spreading by random two-qubit gates}\label{sec:spread}

\begin{proposition}\label{pr:spread}
Let \(G_n\) be connected graphs on \(n\) vertices with maximal degree at most \(d\). Suppose that each \(G_n\) contains a Hamilton path and that its edges are partitioned into \(f\) perfect matchings, with \(d\) and \(f\) fixed. Let the Clifford layers use these matchings in turn, with independent uniform two-qubit Clifford gates. Then \textup{(H1)} holds, and \textup{(H2)} holds with \(w=\lceil\log^4n\rceil\).
\end{proposition}

The periodic square lattice with even \(L\ge4\) satisfies the hypotheses with \(d=f=4\).

\begin{proof}[Proof of Theorem~\ref{th:main}]
Use Theorem~\ref{th:crit} with \(q=2\) and no exceptional positions, filling up the layers with identities. If \(\|V_i-\lambda I\|\le\delta=a\sqrt{\log n/N}\) for a complex number \(\lambda\) and \(P\ne I\), then \(|v_i(P)|\le\|V_i-\lambda I\|\le\delta\), because \(v_i(P)\) is the normalized trace of \(P(V_i-\lambda I)\). So we can take \(b_i=\min(1,\delta)\). There are at most \(N=nt\) positions, hence \(T\le N\delta^2=a^2\log n\). In \(4w+1\) successive layers the sum is at most
\[
 (4w+1)\,n\,\delta^2=(4w+1)\,\frac{a^2\log n}{t}\le(4w+1)\,a^2n^{-\gamma}\log n\le n^{-\gamma/2}
\]
for large \(n\). With Proposition~\ref{pr:spread} all assumptions hold, with constants that depend only on \(a\) and \(\gamma\).
\end{proof}

The rest of this section proves Proposition~\ref{pr:spread}. Assumption (H1) holds because the uniform law on the two-qubit Clifford group is invariant under multiplication by Pauli strings on either side. For (H2), the layers are independent, so there is nothing to condition on. A uniform two-qubit Clifford gate maps the zero label of its pair to zero and each nonzero label to a uniform one of the 15 nonzero labels, and so does its inverse. This turns the evolution of labels into a Markov chain on \(\F_2^{2n}\) \cite{HL}.

\subsection{A spectral gap}

Regard functions on labels as elements of \((\C^4)^{\otimes n}\) with the standard inner product. At each site let \(u\) be the indicator of the zero label and let \(v=\frac12(1,1,1,1)\). These are unit vectors with \(\ang{u,v}=\frac12\). The transition matrix of a random gate on the edge \(e\) is symmetric, and it is the orthogonal projection \(P_e\) onto the span of \(uu\) and \(vv\) on this edge. Let \(h_e=1-P_e\).

\begin{lemma}\label{le:gap}
The common range \(\mathcal K\) of all \(P_e\) is spanned by \(u^{\otimes n}\) and \(v^{\otimes n}\), and \(\sum_e\|h_e\phi\|^2\ge\frac15\|\phi\|^2\) for \(\phi\perp\mathcal K\).
\end{lemma}

The constant \(\frac15\) for paths is Theorem~2.7 of Baer and Haah \cite{BH}, who prove it for every representation of the Clifford group. We include a short proof for the representation that we need.

\begin{proof}
A vector in the range of every \(P_e\) lies in \(\operatorname{span}\{u,v\}^{\otimes n}\). In the basis of products of \(u\) and \(v\), the range of \(P_e\) consists of the combinations of products that have equal letters at the two ends of \(e\). As the graph is connected, only the two constant products remain. The same holds if only the edges of the Hamilton path are used.

Let \(e=\{1,2\}\) and \(e'=\{2,3\}\) be successive edges of the path. We claim that the principal angles between the ranges of \(P_e\) and \(P_{e'}\), apart from the angles 0 and \(\pi/2\), have cosine \(\frac25\). If the third site is in a state orthogonal to \(\operatorname{span}\{u,v\}\), a vector in the range of \(P_e\) is orthogonal to the range of \(P_{e'}\), and similarly for the first site. So we can restrict all three sites to \(\operatorname{span}\{u,v\}\). There the two ranges are spanned by
\[
 uuu,\ vvv,\ uuv,\ vvu\qquad\text{and}\qquad uuu,\ vvv,\ vuu,\ uvv .
\]
Remove the components along the common vectors \(uuu\) and \(vvv\). With \(r=\frac12\), the Gram matrices of \((uuv,vvu)\), of \((vuu,uvv)\) and of \((uuu,vvv)\) are all equal to \(\Gamma\), the matrix of inner products between the first two pairs is \(\Theta\), and that of either pair with the common vectors is \(\Xi\), where
\[
 \Gamma=\begin{pmatrix}1&r^3\\r^3&1\end{pmatrix},\qquad
 \Theta=\begin{pmatrix}r^2&r\\r&r^2\end{pmatrix},\qquad
 \Xi=\begin{pmatrix}r&r^2\\r^2&r\end{pmatrix}.
\]
After the removal the Gram matrices are \(\Gamma-\Xi\Gamma^{-1}\Xi\) and the cross matrix is \(\Theta-\Xi\Gamma^{-1}\Xi\). All these matrices are diagonal in the basis \((1,1),(1,-1)\). On \((1,1)\) the two values are \(\frac98-\frac12=\frac58\) and \(\frac34-\frac12=\frac14\), with ratio \(\frac25\). On \((1,-1)\) they are \(\frac78-\frac1{14}=\frac{45}{56}\) and \(-\frac14-\frac1{14}=-\frac{18}{56}\), with ratio \(-\frac25\). This proves the claim.

Complementary projections have the same nontrivial principal angles. On a plane where \(h_e\) and \(h_{e'}\) are projections onto two lines whose angle has cosine \(\frac25\), the sum \(h_e+h_{e'}\) has eigenvalues \(1\pm\frac25\). Since \(h_eh_{e'}+h_{e'}h_e=(h_e+h_{e'})^2-(h_e+h_{e'})\), it follows that
\[
 h_eh_{e'}+h_{e'}h_e\ge-\tfrac25(h_e+h_{e'}),
\]
and this also holds on the remaining space, where the two projections commute. Let \(H\) be the sum of \(h_e\) over the path. Edges that are not adjacent have commuting projections with \(h_eh_{e'}\ge0\), and every edge has at most two neighbours on the path. So \(H^2\ge H-\frac45H=\frac15H\). The kernel of \(H\) is \(\mathcal K\), so \(H\ge\frac15\) on \(\mathcal K^\perp\). The other edges only add nonnegative terms.
\end{proof}

\begin{lemma}\label{le:sweep}
Let \(\phi_0\perp\mathcal K\), and let \(\phi_*\) be obtained from \(\phi_0\) by applying every \(P_e\) once, in any order. Then \(\|\phi_*\|^2\le(1-\delta_d)\|\phi_0\|^2\) with \(\delta_d=1/(1+20(d-1)^2)\).
\end{lemma}
\begin{proof}
Let \(\phi_i\) be the vector after the \(i\)th projection, which belongs to the edge \(e_i\), and let \(\Delta_i=\|\phi_i-\phi_{i-1}\|\). Then \(\Delta_i^2=\|\phi_{i-1}\|^2-\|\phi_i\|^2\). Right after its own update \(h_{e_i}\phi_i=0\). A later projection on a disjoint edge commutes with \(h_{e_i}\) and does not increase \(\|h_{e_i}\phi\|\). One on an edge that meets \(e_i\) increases it by at most the length of its step. There are at most \(2(d-1)\) such edges, so by the Cauchy--Schwarz inequality
\[
 \sum_i\|h_{e_i}\phi_*\|^2\le\sum_i2(d-1)\!\!\sum_{k:\,e_k\text{ meets }e_i}\!\!\Delta_k^2\le4(d-1)^2\bigl(\|\phi_0\|^2-\|\phi_*\|^2\bigr).
\]
All vectors stay orthogonal to \(\mathcal K\). By Lemma~\ref{le:gap} the left side is at least \(\frac15\|\phi_*\|^2\).
\end{proof}

\subsection{Proof of Proposition~\ref{pr:spread}}

Fix a label \(x\ne0\) and \(w=\lceil\log^4n\rceil\) successive layers, and let \(\mu\) be the law of \(\hC_{j+1}\cdots\hC_{j+w}x\). Let \(\pi\) be the uniform law on the \(4^n-1\) nonzero labels. The function \(\delta_x-\pi\) is orthogonal to the indicator of the zero label and to the constants, hence to \(\mathcal K\), and its norm is at most 1. Among the \(w\) layers there are \(\lfloor w/f\rfloor\) disjoint groups of \(f\) successive layers, and each group applies every \(P_e\) once. By Lemma~\ref{le:sweep}, for every label \(y\)
\begin{equation}\label{eq:point}
 \mu(y)\le\frac1{4^n-1}+(1-\delta_d)^{\lfloor w/f\rfloor/2} .
\end{equation}

Let \(z+\cI\) be a translate of an isotropic subspace. Call the number of sites where a label is nonzero its weight. There are at most \((\ell+1)(3n)^\ell=e^{O(\log^3n)}\) labels of weight at most \(\ell=\lfloor\log^2n\rfloor\). By \eqref{eq:point} their total probability is at most \(e^{O(\log^3n)}\bigl(4^{1-n}+e^{-\Omega(\log^4n)}\bigr)\), which is smaller than every power of \(1/n\).

For labels of larger weight we use that the last layer applied is a perfect matching. Given that its pair is nonzero, the new label of a pair is uniform on 15 values. So given which of the two sites carry a nonzero label, these nonzero labels are independent and uniform on three values. The pairs are independent. Hence, conditionally on the support \(\Sigma\) of the final label, its values on \(\Sigma\) are independent and uniform on three values. Two elements of \(z+\cI\) with support \(\Sigma\) differ by an element of \(\cI\) that vanishes outside \(\Sigma\). These elements of \(\cI\) form an isotropic subspace of \(\F_2^{2|\Sigma|}\), whose dimension is at most \(|\Sigma|\). So at most \(2^{|\Sigma|}\) labels with support \(\Sigma\) lie in \(z+\cI\), and the conditional probability of this set is at most \((2/3)^{|\Sigma|}\). For \(|\Sigma|>\ell\) this is at most \((2/3)^{\log^2n}\), again smaller than every power of \(1/n\). The bounds do not depend on \(x\), \(z\), \(\cI\) or \(j\). This proves the proposition and completes the proof of Theorem~\ref{th:main}.\qed

\begin{remark}
Theorem~\ref{th:main} holds with the same proof for the graphs in Proposition~\ref{pr:spread} in place of the square lattice. It also allows at most \(\alpha\log n\) arbitrary one- and two-qubit gates among the perturbations, at positions fixed in advance.
\end{remark}

\section{The echo varies from circuit to circuit}\label{sec:var}

We prove Proposition~\ref{pr:var}. Now \(V_j=\prod_xe^{i\theta Z_x}\) with \(\theta=\eta/\sqrt N\). The positions are the pairs \((x,j)\) of a site and a layer.

\subsection{Reduction to pairs of rotations}

Use the random frames of Section~\ref{sec:proof}. Conjugation with a Pauli string changes \(e^{i\theta Z_x}\) to \(e^{i\sigma\theta Z_x}\) with \(\sigma=\pm1\), and the signs \(\sigma_{x,j}\) are independent and fair. The words in \(F_2\) and \(X\) contain \(B\) four times, so \(\tau=1\). Hence \(F_2\) and \(X\) are equal to the same quantities for a circuit with independent uniform Clifford gates \(C'\) and independent signs \(\sigma\). In particular the variances are the same. Expand each rotation as \(\cos\theta+i\sigma\sin\theta\,Z\). The sectors are now sets \(S\) of positions, those where the sine is chosen an odd number of times, and
\[
 F_2=\sum_S\Bigl(\prod_{i\in S}\sigma_i\Bigr)f_S(C') .
\]
The variance is at least the mean of the conditional variance given \(C'\), so
\begin{equation}\label{eq:varlow}
 \Var F_2\ge\sum_{S\ne\emptyset}\E f_S(C')^2 .
\end{equation}
The coefficients \(f_S(C')\) are real because \(F_2\) is real. Indeed \(\rho\) commutes with \(M\) and the adjoint of \((AM)^4\) is \((MA)^4=M(AM)^4M\). The same holds for the word in \eqref{eq:X}, whose adjoint is also its conjugate by \(M\), and so \eqref{eq:varlow} holds for \(X\) with its own coefficients. We bound the sum from below by the sets \(S=\{(x,j),(x,j+1)\}\) with \(\frac58t\le j\le\frac34t\).

\subsection{Two rotations}

Fix such a pair and suppose first that all other rotations are removed. Let \(\sigma,\sigma'\) be the signs at \((x,j)\) and \((x,j+1)\). Write
\[
 U=E\,e^{i\sigma'\theta Z_x}C'_{j+1}e^{i\sigma\theta Z_x}\Phi,\qquad E=C'_t\cdots C'_{j+2},\quad\Phi=C'_j\cdots C'_1 .
\]
We call \(C'\) \emph{good} if the following three events occur.
\begin{enumerate}
\item[(i)] \(C_{j+1}'^\dagger Z_xC_{j+1}'=\epsilon Z_x\) with \(\epsilon=\pm1\).
\item[(ii)] \(E^\dagger BE\) anticommutes with \(Z_x\).
\item[(iii)] \(\Phi M\Phi^\dagger\) anticommutes with \(Z_x\).
\end{enumerate}

\begin{lemma}\label{le:two}
If \(C'\) is good and all other rotations are removed, then
\[
 F_2=\cos^2(8\theta)-\epsilon\,\sigma\sigma'\sin^2(8\theta),\qquad X=\tfrac12(F_2-1).
\]
\end{lemma}
\begin{proof}
By (i) the two rotations combine, \(U=EC'_{j+1}e^{iuZ_x}\Phi\) with \(u=\theta(\sigma+\epsilon\sigma')\). Let \(B_*=(EC'_{j+1})^\dagger B\,EC'_{j+1}\) and \(M_*=\Phi M\Phi^\dagger\). These are Pauli strings up to sign. Both anticommute with \(Z_x\), the first by (i) and (ii). So \(A=\Phi^\dagger B_*e^{2iuZ_x}\Phi\). For real \(\alpha_1,\alpha_2\) and the sign \(\nu\) defined by \(M_*B_*=\nu B_*M_*\) we have
\begin{equation}\label{eq:block}
 B_*e^{i\alpha_1Z_x}M_*\,B_*e^{i\alpha_2Z_x}M_*=\nu\,e^{-i(\alpha_1+\alpha_2)Z_x},
\end{equation}
because moving \(e^{i\alpha Z_x}\) through \(M_*\) or \(B_*\) changes the sign of \(\alpha\). With \(\alpha_1=\alpha_2=2u\) and squaring, \((AM)^4=\Phi^\dagger e^{-8iuZ_x}\Phi\). The Pauli string \(\Phi^\dagger Z_x\Phi\) anticommutes with \(M\) by (iii), and \(M\) commutes with \(\rho\), so \(\Tr\rho\,\Phi^\dagger Z_x\Phi=0\). Therefore \(F_2=\cos(8u)\), which is the stated expression since \(\epsilon,\sigma,\sigma'=\pm1\).

For the second term in \(X\), the cut lies before layer \(j\). Conjugation of the later part of the circuit by the inserted string \(P\) multiplies \(B_*\) by a sign, and it multiplies \(u\) by the sign \(c(P)\) which says whether \(P\) commutes with the pullback of \(Z_x\) to the cut. The sign of \(B_*\) cancels because \(P\) occurs in two factors, and so does that of \(Q\). By \eqref{eq:block} the word in \eqref{eq:X} is the expectation of \(\Phi^\dagger e^{-4iu(c(P)+c(Q))Z_x}\Phi\), which equals \(\cos\bigl(4u(c(P)+c(Q))\bigr)\) as before. Since \(c(P)\) and \(c(Q)\) are independent fair signs, the average is \(\frac12(\cos8u+1)\).
\end{proof}

\begin{lemma}\label{le:good}
If \(t\ge10^4L\), then \(C'\) is good with probability at least \(\frac1{100}\).
\end{lemma}

We prove this in Section~\ref{sec:good}. Assume it for now.

\subsection{Putting back the other rotations}

Let \(f(\theta)\) be the coefficient of \(\sigma\sigma'\) in \(F_2\) for a good \(C'\) in the full circuit, and let \(f_0(\theta)=-\epsilon\sin^2(8\theta)\) be the one from Lemma~\ref{le:two}. Every rotation occurs 8 times in the word. If the cosine is chosen in all occurrences of the other \(N-2\) rotations, the contribution to \(f\) is \(f_0(\theta)\cos^{8(N-2)}\theta\). In all other terms each of the other rotations has an even number of sines, and at least one of these numbers is positive. There are 128 odd and 127 nonempty even subsets of 8 occurrences, so these terms add up to at most
\[
 (128\theta)^2\bigl[(1+127\theta^2)^{N}-1\bigr]\le(128\theta)^2\bigl(e^{127\eta^2}-1\bigr)
\]
in modulus. Since \(|f_0|\le64\theta^2\) and \(1-\cos^{8N}\theta\le8N(1-\cos\theta)\le4N\theta^2=4\eta^2\), we get
\[
 |f-f_0|\le\theta^2\bigl[256\,\eta^2+2^{14}\bigl(e^{127\eta^2}-1\bigr)\bigr]\le3\,\theta^2\qquad\text{for }0<\eta\le10^{-3}.
\]
On the other hand \(|f_0|\ge32\,\theta^2\), because \(\sin y\ge y/\sqrt2\) for \(0\le y\le1\). So \(|f|\ge29\,\theta^2\).

For \(X\) the same estimate holds for the word in \eqref{eq:X}, for all \(P\) and \(Q\). The coefficient of \(\sigma\sigma'\) in \(X\) without the other rotations has modulus \(\frac12\sin^2(8\theta)\ge16\,\theta^2\), and it changes by at most \(6\,\theta^2\). So for both quantities the coefficient has modulus at least \(8\,\theta^2=8\eta^2/N\) when \(C'\) is good.

Since \(t\ge10^4L\ge4\cdot10^4\), there are at least \(t/8-1\ge t/9\) admissible values of \(j\), and hence at least \(N/9\) different sets \(S\). By \eqref{eq:varlow} and Lemma~\ref{le:good},
\[
 \Var F_2,\ \Var X\ \ge\ \frac N9\cdot\frac1{100}\cdot\Bigl(\frac{8\eta^2}N\Bigr)^2=\frac{64\,\eta^4}{900\,N}\ge\frac{\eta^4}{20N}.
\]

If \(\theta=0\), then \(A\) and \(M\) are Pauli strings up to sign, \((AM)^2=\pm1\), and \(F_2=1\). Inserted strings only change signs that cancel, so \(X=0\). For \(\theta=\eta/\sqrt N\) the average over the signs is \(f_\emptyset\). By the same count \(|f_\emptyset-1|\le4\eta^2+e^{127\eta^2}-1\le132\,\eta^2\), so the average of \(F_2\) over circuits is within \(132\,\eta^2\) of 1. Proposition~\ref{pr:var} is proved, up to Lemma~\ref{le:good}.

\subsection{The probability of a good pair}\label{sec:good}

The three events depend on the disjoint sets of layers \(\{j+1\}\), \(\{j+2,\dots,t\}\) and \(\{1,\dots,j\}\). For the second one, note that \(E\) contains only layers after \(j+1\). So the events are independent. Event (i) has probability \(\frac1{15}\). Events (ii) and (iii) both ask that a nonzero label, evolved through at least \(t/4-1\) layers of random gates, anticommutes with \(Z_x\). The label at \(x\) is \(X\), \(Y\) or \(Z\) with equal probability when it is nonzero. So it is enough to show the following.

\begin{lemma}\label{le:occ}
Let a nonzero label evolve through \(4m\) successive layers of random gates on the periodic square lattice, forwards or backwards, with \(m\ge624L\). For each site \(x\) the final label is nonzero at \(x\) with probability at least \(\frac35\).
\end{lemma}

Indeed \(t/4-1\ge4\cdot624L\), and further layers can be put at the beginning, where they map the label to another nonzero label. Then each of the events (ii) and (iii) has probability at least \(\frac23\cdot\frac35=\frac25\), and \(\frac1{15}\cdot\frac4{25}\ge\frac1{100}\), which is Lemma~\ref{le:good}.

\begin{proof}[Proof of Lemma~\ref{le:occ}]
Only the support of the label matters. A random gate on \(\{a,b\}\) acts as follows on the support. If neither site is occupied, nothing happens. Otherwise the new support on \(\{a,b\}\) is a random set \(\Pi\), which is \(\{a\}\), \(\{b\}\) or \(\{a,b\}\) with probabilities \(\frac15,\frac15,\frac35\), corresponding to 3, 3 and 9 of the 15 nonzero labels. We can draw such a set for every gate, also when it is not needed. Growth processes of this kind describe operator spreading in random circuits \cite{NVH}.

\emph{Dual process.} Follow the final site \(x\) backwards. Let \(\mathcal D\) be the set of sites at a given time with the property that \(x\) is occupied at the end if and only if the support meets \(\mathcal D\) at that time. At the end \(\mathcal D=\{x\}\). Going back through a gate on \(\{a,b\}\), the support after the gate meets \(\mathcal D\cap\{a,b\}\) if and only if \(\Pi\) meets \(\mathcal D\) and the support before the gate meets \(\{a,b\}\). So \(\mathcal D\) stays the same if it contains both or neither of \(a\) and \(b\). If it contains exactly one of them, we call the gate \emph{mixed}. Then \(\Pi\) meets \(\mathcal D\) with probability \(\frac45\), and in this case \(\mathcal D\) gains the other site. With probability \(\frac15\) it loses the one it had. Thus \(|\mathcal D|\) performs, at the mixed gates, a random walk with steps \(+1\) and \(-1\) of probabilities \(\frac45\) and \(\frac15\), started at 1 and absorbed at 0 and \(n\). It reaches \(n\) with probability \(\frac{1-1/4}{1-4^{-n}}\ge\frac34\). If \(\mathcal D\) contains all sites, then \(x\) is occupied at the end, because the initial label is nonzero. It remains to show that the walk is absorbed within \(m\) blocks of four layers, except with probability at most \(0.12\).

\emph{Many mixed gates in every block.} Let \(\mathcal D\) be the set at the start of a block, with \(0<|\mathcal D|<n\), and let \(k=\min(|\mathcal D|,n-|\mathcal D|)\). We first show that at least \(\sqrt k/2\) edges join \(\mathcal D\) to its complement. Let \(\mathcal D'\) be the smaller of the two sets, so \(|\mathcal D'|=k\le L^2/2\). If \(\mathcal D'\) contains no full row and no full column, then every row and every column that it meets contains such an edge. If it meets \(r_1\) rows and \(r_2\) columns then \(r_1r_2\ge k\), so there are at least \(r_1+r_2\ge2\sqrt k\) such edges. If it contains a full row, then it meets every column, and at most \(k/L\le L/2\) columns are full. So at least \(L/2\ge\sqrt{k/2}\) columns contain such an edge. The case of a full column is the same.

A block contains one gate on each edge. An edge that joins \(\mathcal D\) to its complement at the start of the block is either mixed when its gate comes, or one of its ends was changed before by a mixed gate on an edge that meets it. Each edge meets 6 others, so there are at least \(\sqrt k/14\) mixed gates in the block.

\emph{Absorption time.} Give each mixed gate the charge \(1/\sqrt{\min(|\mathcal D|,n-|\mathcal D|)}\), computed just before the gate. If a block starts with \(k\) as above and contains \(h\ge\sqrt k/14\) mixed gates, then the minimum never exceeds \(k+h\) during the block, and the charge of the block is at least
\[
 \frac h{\sqrt{k+h}}\ge\frac{\sqrt k/14}{\sqrt{k+\sqrt k/14}}=\frac1{14\sqrt{1+1/(14\sqrt k)}}\ge\frac1{15},
\]
because the left side increases with \(h\). So the expected number of blocks that start before absorption is at most 15 times the expected total charge. A walk with steps \(\pm1\) of probabilities \(\frac45,\frac15\) returns to its present value with probability at most \(\frac15+\frac45\cdot\frac14=\frac25\). Hence the expected number of visits to each value is at most \(\frac53\), and the expected total charge is at most
\[
 \frac53\sum_{k=1}^{n-1}\frac1{\sqrt{\min(k,n-k)}}\le\frac53\cdot2\cdot2\sqrt{n/2}=\frac{10\sqrt2}{3}\,L .
\]
The expected number of blocks before absorption is at most \(50\sqrt2\,L\le71L\). By Markov's inequality the walk is not absorbed within \(m\ge624L\) blocks with probability at most \(71/624<0.12\). So \(x\) is occupied with probability at least \(0.75-0.12>\frac35\).
\end{proof}

\section{Remarks on the range of the method}\label{sec:open}

The proof uses the weakness of the perturbations in two places. The total weight \(T=O(\log n)\) keeps the sums \eqref{eq:mass} polynomial, and the small weight in every short time window makes clusters of marks expensive. For perturbations of a fixed strength at a positive fraction of the positions, both \(T\) and the weight of a window are of order \(n\) or larger, the absolute sums over paths grow exponentially, and the argument gives nothing. A treatment of such circuits would have to use cancellations between paths inside one sector, which we bound by absolute values.

Theorem~\ref{th:crit} says nothing about circuits that conserve a charge. If the Clifford gates commute with \(\sum_xZ_x\), they permute the operators \(Z_x\). A product of such operators then never leaves the isotropic subspace of these products, so (H2) fails, and so does (H1).

Proposition~\ref{pr:var} gives a lower bound on the fluctuations at the angle \(\eta/\sqrt N\). We do not determine their size, and there is no such bound for every circuit family in Theorem~\ref{th:crit}. Without perturbations, for example, \(F_2\) does not fluctuate at all.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, run numerical checks of some of the identities, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}